\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Matrix multiplication overlap: a border rank bound and local maxima},pdfauthor={Zhonghan Wang}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\newcommand{\F}{\mathrm F}
\newcommand{\br}{\underline{\mathrm R}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\E}{\mathbb E}
\newcommand{\CC}{\mathbb C}
\newcommand{\UU}{\mathcal U}
\newcommand{\VV}{\mathcal V}
\newcommand{\LL}{\mathcal L}
\begin{document}
\begin{center}
{\LARGE\bfseries Matrix multiplication overlap\\[3pt] {\Large A border rank bound and local maxima}\par}
\medskip
{\large Zhonghan Wang\par}
{\small Preprint v1.0.0 \quad 18 December 2026 \quad
\href{https://doi.org/10.5281/zenodo.25364390}{doi:10.5281/zenodo.25364390}}
\end{center}
\begin{abstract}
We bound the part of the matrix multiplication coefficient tensor that can
be captured by four complex products, even in a limit. Measured by squared
Frobenius projection, the overlap is at most $96/(9+\sqrt{39})$, uniformly
in the matrix size. A stationarity condition identifies two orthonormal
systems on each shared index. A quadratic estimate for probability vectors
forces two index sizes down to two, where a skew-symmetric flattening
suffices. We also give an explicit family for which the identity is a local
maximum under complex changes of basis at every finite tensor power.
A fixed invertible filter improves the score already at one copy.
This second result concerns optimization on an orbit without a rank cap.
\end{abstract}

\section{The approximation problem}
For positive integers $m,s,t$, write
\[
 M=M_{m,s,t}=\sum_{\ell=1}^m\sum_{x=1}^s\sum_{z=1}^t
 e_{\ell x}\otimes e_{\ell z}\otimes e_{xz}.
\]
Work over $\CC$, with Hermitian products linear in the second argument.
Write $L(X)=\ip M X$ and $A(X)=|L(X)|^2/\norm X_\F^2$, with $A(0)=0$.
Thus $\min_{\lambda\in\CC}\norm{M-\lambda X}_\F^2=mst-A(X)$.
The border rank $\br(X)$ is the least $r$ allowing a limit of sums of
$r$ decomposable tensors. The three mode ranks are the matrix ranks of the
three one-versus-two flattenings. Each is at most $\br(X)$.
\begin{theorem}\label{main}
Suppose $\br(X)\le r$ and one mode rank is at most four. Then
\[
 A(X)\le r/h,\qquad h=\frac{9+\sqrt{39}}{24}.
\]
In particular, if $\br(X)\le4$, then $A(X)\le 4/h <6.30<4^{4/3}$.
\end{theorem}
For $M_{2,2,2}$, Lemma~\ref{short} gives the stronger bound $A(X)\le6$ at border rank four.
Four distinct summands give score four, leaving a gap to the bound.
For border rank at most five, any violation of $A(X)\le5^{4/3}$ must
have all three mode ranks five, since $5/h<5^{4/3}$.

Denker et al.~\cite[Appendix G]{DSKG} study the normalized overlap
$A(X)/(mst)$ and report numerical searches for matrix multiplication tensors.
Bl{\"a}ser, Christandl and Zuiddam~\cite{BCZ} prove border support rank seven
for $M_{2,2,2}$. Here the support may change.
Our skew flattening is related to the exterior-power methods of~\cite{LM}.
The proof is self-contained. Coefficient error gives no uniform relative
guarantee over input pairs. We do not settle $A(X)\le\br(X)^{4/3}$ in general.
\newpage
\section{The two ends of a shared index}
Fix the format and the mode of rank at most four. Maximize $A$ on the feasible
unit sphere. Both constraints are closed, so this set is compact and contains a target coordinate tensor
for $r\ge1$. The zero case is immediate. Choose phase so $L(X)=\sqrt A>0$.
A map on any one mode preserves the rank bounds. Differentiate the
quotient at $X$ along $HX$ and $iHX$, with $H$ acting on that mode.
This gives the complex identity
\[
 L(HX)=\sqrt A\,\ip X{HX}.
\]
Use orthonormal eigenvectors of the three mode Gram matrices on their
positive supports to write
\[
 X=\sum_{i,j,k}T_{ijk}U_i\otimes V_j\otimes W_k .
\]
Here the factors have shapes $m\times s,m\times t,s\times t$.
Denote the positive eigenvalue lists by $p,q,f$, of lengths $a,b,c$.
For example $\sum_{j,k}T_{ijk}\overline{T_{i'jk}}=p_i\delta_{ii'}$.
All three lists sum to one. Put
\begin{align*}
 K_{ix,jz}&=\sum_k T_{ijk}W_k(x,z),&
 P&=\diag(p)\otimes I_s,&Q&=\diag(q)\otimes I_t,\\
 \UU_{ix,\ell}&=U_i(\ell,x),&
 \VV_{jz,\ell}&=V_j(\ell,z).
\end{align*}
Taking $H$ to send a single mode eigenvector to a coordinate vector and to
annihilate its orthogonal complement gives
\[
 K\VV=\sqrt A\,P\overline{\UU},\qquad
 K^{\mathrm T}\UU=\sqrt A\,Q\overline{\VV}.
\]
The bar denotes entrywise conjugation, the superscript $\mathrm T$ ordinary
transpose, and $*$ adjoint. Computing $\UU^{\mathrm T}K\VV$ in both ways
gives $E=\UU^{\mathrm T}P\overline{\UU}=\VV^*Q\VV$ of trace one.
Diagonalize $E$ with a unitary $G$ by replacing $\UU,\VV$ with
$\UU\overline G,\VV G$. This pair of changes preserves $M$ and the score.
Here the first factor in $E$ uses an ordinary transpose and its partner
is entrywise conjugated.
Every zero diagonal entry kills the corresponding columns on both sides.
Keep the $k_0$ positive entries $w_\ell$ and denote the columns by
$u_\ell,v_\ell$. Define probability vectors
\[
 y_{\ell j}=\frac{q_j}{w_\ell}\sum_z |V_j(\ell,z)|^2,\qquad
 \sum_\ell w_\ell y_\ell=q.
\]
\begin{lemma}\label{edge}
On this shared index,
$\displaystyle w_\ell\le c/A$ and
$\displaystyle C=\ip{\sum_\ell w_\ell y_\ell}{\sum_\ell y_\ell}\le a/A$.
\end{lemma}
\begin{proof}
Project both ends of the shared index to coordinate $\ell$, obtaining $Y$.
In $L(Y)$ the second projection is redundant, so stationarity gives
$L(Y)=\sqrt A\,w_\ell$. The first projection alone leaves squared norm
$w_\ell$. In the third flattening the restricted target is an identity
matrix on the surviving coordinates. As $\rank(Y_{(3)})\le c$,
the nuclear norm bound gives $Aw_\ell^2\le c\norm Y_\F^2\le cw_\ell$.
\newpage
For the second estimate, $l_\ell=P^{1/2}\overline{u_\ell}/\sqrt{w_\ell}$
form an orthonormal system, as do $Q^{1/2}v_\ell/\sqrt{w_\ell}$.
Conjugating the second stationarity equation shows that
$(P^{-1/2}K)^*l_\ell=\sqrt A\,Qv_\ell/\sqrt{w_\ell}$. By Bessel's inequality,
\[
 a=\norm{P^{-1/2}K}_\F^2\ge A\sum_\ell
 \frac{\norm{Qv_\ell}^2}{w_\ell}
 =A\sum_{\ell,j}q_j y_{\ell j}=AC.
\]
The first equality follows from orthonormality of the $W_k$ and the
squared slice norms $p_i$.
\end{proof}
\section{A four-coordinate estimate}
\begin{lemma}\label{prob}
If $k_0\ge3$, $b\le4$ and $w_\ell\le h$, then $C\ge h$.
\end{lemma}
\begin{proof}
Pad the vectors by zeros to length four. With the vectors fixed, $C$ is
linear in the weights. Since $1/2<h<1$, a minimum on the capped simplex is
attained by assigning $h$ and $\beta=1-h$ to two indices and zero elsewhere.
Write $x,y$ for their probability vectors and $z$ for any third one.
Set $p=h x+\beta y$ locally in this proof, and sort all coordinates
together so $p_1\ge p_2\ge p_3\ge p_4$. Positivity yields
\[
 C\ge\ip p{x+y+z}\ge \frac{\norm p^2}{\beta}
 -d\ip p{hx}+p_4,\qquad d=\beta^{-1}-h^{-1}>0.
\]
Since $hx_1\le p_1$, we have $\ip p{hx}\le hp_2+(p_1-p_2)p_1$.
With $t=p_1+p_2$, this proves
\[
 C\ge\frac{p_1^2+p_2^2}h+\frac{p_3^2+p_4^2}{\beta}
       +d(t-h)p_2+p_4 .
\]
Set $D=12h\beta-1$ and $t_0=h(3+2h-6h^2)/D$. Completing squares
writes the right side as
\begin{align*}
 &h+\frac{\beta(-96h^2+72h-7)}{8D}
       +\frac{D(t-t_0)^2}{8h\beta^2}\\
 &\quad+\frac2h\left(p_2-\frac t2+\frac{hd(t-h)}4\right)^2
       +\frac2\beta\left(p_4-\frac{1-t}2+\frac\beta4\right)^2 .
\end{align*}
Now $96h^2-72h+7=0$ and $40/63<h<2/3$ gives $D>0$.
\end{proof}
If $A>r/h$, label the small mode as the second end of either incident
index. Lemma~\ref{edge} gives $w_\ell<h$ and $C<h$ since $a,c\le r$.
By Lemma~\ref{prob} each incident index has at most two active coordinates.
The two unitary changes act on distinct factors at their common mode,
so both reductions hold simultaneously.
\newpage
\section{The two short indices}
\begin{lemma}\label{short}
In format $M_{2,2,n}$, $A(X)\le 3r/2$ whenever $\br(X)\le r$.
\end{lemma}
\begin{proof}
Let $W_a$ denote $v\mapsto e_a\times v$ on $\CC^3$ with the bilinear
cross product. Use the following matrix, written in $3\times3$ blocks,
where $\mathrm i^2=-1$.
\[
 B=\begin{pmatrix} W_3&W_1-\mathrm i W_2\\
 W_1+\mathrm i W_2&-W_3\end{pmatrix}.
\]
Direct multiplication gives $(B^*B-I)(B^*B-4I)=0$ and $\tr(B^*B)=12$.
The singular values are $2,2,1,1,1,1$. Slice $X$ at the common mode
of the two short indices and put
$\LL(X)=\sum_{i,j=1}^2 X_{ij}\otimes B_{ij}$.
For a decomposable tensor this is a rank-one matrix tensored with a
skew-symmetric three-by-three matrix. Hence $\rank\LL(X)\le2r$, also
on taking limits. After row and column permutations $\LL(M)$ is the
direct sum of $n$ copies of $B$.

Independently choose uniform signed permutation matrices on the three
shared indices, applying each at both ends. Write $g$ for the resulting
unitary action. Sign averaging kills all unmatched indices. Permuting
the remaining coordinates uniformly gives $\E gX=L(X)M/(4n)$.
In the norm of $\LL(gX)$ the two external mode actions are isometries.
At the sliced mode, the signs kill cross terms between distinct slices,
and the permutations distribute each slice uniformly over four positions.
Thus $\E\norm{\LL(gX)}_\F^2=\norm B_\F^2\norm X_\F^2/4=3\norm X_\F^2$.
Using the nuclear norm and Cauchy--Schwarz gives
\[
 2|L(X)|=\norm{\E\LL(gX)}_*
  \le \E\norm{\LL(gX)}_*
  \le\sqrt{2r\,\E\norm{\LL(gX)}_\F^2}.
\]
Squaring proves the claim.
\end{proof}
\begin{proof}[Conclusion of Theorem~\ref{main}]
Project away the zero coordinates from Section 3 and pad with zeros
to get the two short indices of Lemma~\ref{short}. These maps preserve
the score and cannot increase border rank. Thus $A\le3r/2<r/h$,
contradicting the assumed violation.
\end{proof}
\newpage
\section{A finite separation between two error tests}
For $P=M_{2,2,2}/\sqrt8$, Lemma~\ref{short} gives $A(X)\le6$ for $\br(X)\le4$. Optimizing the scalar as in Section 1 gives
\[
 \min_{\br(X)\le4}\norm{P-X}_\F\ \ge\
 \sqrt{1-6/8}=1/2.
\]
Compare a test in the symmetric power of the ambient tensor space.
For each integer $m\ge1$, let $W$ be the complex span of
\[
 [z^j](P+zY)^{\otimes m},\quad \lceil m/2\rceil\le j\le m,\quad
 \rank_{\rm tensor}(Y)\le4 .
\]
The bracket denotes coefficient extraction. The distance from
$P^{\otimes m}$ to $W$ is zero for every $m$.

Indeed, split the eight summands of $P$ into two groups of four with
sums $U,V$. In the symmetric algebra, $W$ contains $P^{m-j}U^j$ and
$P^{m-j}V^j$ for all indicated $j$ by the binomial formula.
Every monomial $U^iV^{m-i}$ contains at least $\lceil m/2\rceil$ factors
of one of the two vectors. If it is $U$, replace $V$ by $P-U$ and
expand. Every term belongs to $W$. The other case is symmetric.
Now expand $P^m$. The argument applies whenever $P$ splits into two
terms satisfying the rank cap. The span allows linear combinations of coefficients from different
directions. Membership of $P^{\otimes m}$ in it need not give a single
rank-four approximation to $P$, so there is no conflict with the distance
bound. This example gives no asymptotic separation as the size grows.

\section{Local maximization on an orbit}
We next vary three local maps while holding the input tensor fixed.
No border rank constraint on this input is intended. Use bit indices
and write
\[
 E(B)_{ix,jk,yz}=B_{ij}B_{xy}B_{kz},\qquad
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z=\diag(1,-1),\quad M=E(I).
\]
Set $T=M+t(E(X)+E(Z))$, $p=t^2$ and $D=1+2p$.
Use $M^{\otimes N}$ as target for $N$ copies, grouping by vertex.
\begin{theorem}\label{trap}
For $23/50\le t\le93/200$ and every positive integer $N$, the identity
triple is a local but not global maximum of
\[
 (G_A,G_B,G_C)\longmapsto
 A((G_A\otimes G_B\otimes G_C)T^{\otimes N}),\qquad
 G_v\in{\rm GL}_{4^N}(\CC).
\]
The neighborhood may depend on $N$ and $t$.
\end{theorem}
\newpage
\subsection{Second variation}
Use $Y=T^{\otimes N}/D^N$ and $R=M^{\otimes N}-Y$. The three terms
defining $T$ are orthogonal, each unscaled term having squared norm eight.
The reduced matrix at each vertex of $T$ is $2D I_4$.
Indeed a cross term traces an entire edge with orthogonal labels,
and each diagonal term has scalar reduction. The same contraction
between $M$ and $T$ gives $2I_4$. Tensoring these identities gives
$\ip R{H_vY}=0$ for every one-vertex matrix $H_v$.
For $G_v=I+sH_v$, $s$ real, the quadratic coefficient of squared error is
\[
 Q=\norm{\sum_v H_vY}_\F^2-2\operatorname{Re}
          \sum_{u<v}\ip R{H_uH_vY}.
\]
Use $P_0=I,P_1=X,P_2=Z,P_3=XZ$, with multiplication up to sign
given by bitwise exclusive or $\oplus$. For each $(a,b)$ in
$\{0,1,2,3\}^2$, take the three basis elements
\[
 H_A=P_a\otimes P_b,\quad H_B=P_{a\oplus b}\otimes P_b,\quad
 H_C=P_{a\oplus b}\otimes P_a .
\]
The three edge displacements are $(a,b,0),(a\oplus b,0,b),(0,a\oplus b,a)$.
They agree modulo the diagonal subgroup of triples $(i,i,i)$.
Distinct pairs give distinct cosets. Edge matrices are orthogonal, and
$T,M$ have only diagonal labels. Thus different pairs have no cross
terms in either part of $Q$. Words of $N$ such pairs give a complete
basis at each vertex. In a position where two words differ, the displaced
tensors have disjoint label cosets, and the sum of their displacements
lies outside the diagonal subgroup. Thus the Gram term vanishes there
by $\tr(P_i^*P_j)=2\delta_{ij}$, and the double action is orthogonal
to both diagonal tensors. Either zero factor kills the whole contraction.

For a letter and edge $uv$, put
$g=\ip{H_u T}{H_v T}/(8D)$, $b'=\ip M{H_uH_vT}/8$,
$H_v^{\mathrm T}=\epsilon_v H_v$.
Write $\lambda=1/D,\ \mu=2t/D,\ \eta=(1-2p)/D,\ \xi=2p/D$.
\begin{center}
\begin{tabular}{c|c|c|c}
type (count)&negative signs&$(g,b')$ on $e$&other edges\\\hline
zero (1)&none&$(1,1)$&$(1,1)$ twice\\
$S_e$ (6)&none&$(\lambda,1)$&$(\mu,t)$ twice\\
$W_e$ (3)&ends of $e$&$(-\eta,1)$&$(0,0)$ twice\\
$D_e$ (6)&ends of $e$&$(-\xi,0)$&$(0,t),(0,-t)$
\end{tabular}
\end{center}
To obtain the table, multiply the edge labels $I,X,Z$ on the left
by the operator at the first endpoint and on the right by the transpose
at the second. Each equal label contributes two to the edge inner product
before its sign. For instance $(0,1)$ gives $I\otimes X,X\otimes X,
X\otimes I$. On $AC$ the contributions to $Dg$ are $1,p,-p$.
On the other two edges they are $t,t,0$. More explicitly, on $AB,AC,BC$ the $S$ labels $(a,b)$
are $(i,0),(0,i),(i,i)$ respectively for $i=1,2$.
Taking $i=3$ gives the $W$ labels. The remaining six are $D$
with the special edge given by the two negative signs.
\newpage
For a word multiply $g,b',\epsilon_v$ separately over letters.
In $Q/\norm Y_\F^2$ each word yields two real symmetric matrices
with unit diagonal. Their off-diagonal entries on $uv$ are
\[
 (1+\epsilon_u)g-b'\quad\text{and}\quad(1-\epsilon_u)g+b',
\]
for the real and imaginary coefficients respectively. Indeed moving
$H_u$ to the first argument gives the factor $\epsilon_u$ in the
$Y$ part of the residual term. If the two signs differ then $g=0$.

\subsection{Positivity and the kernel}
Discard zero letters and denote the remaining length by $n$.
The all-zero word gives two all-ones matrices, of total nullity four.
For the rest use $p<11/50$, $\mu<2/3$, $\xi<1/3$ and $0<\eta<1$.

\paragraph{Only $S_e$ with a common $e$.}
The imaginary matrix has entries $1,t^n,t^n$ off the diagonal,
so is positive semidefinite of nullity one. The real entries are
$s=2/D^n-1$ and twice $r=2\mu^n-t^n$. Since $-1<s<1$,
positive definiteness reduces to $1+s>2r^2$, equivalently
\[
 2(2t/\sqrt D)^n-(t\sqrt D)^n<1
\]
(the left side is positive). For $n=1$ the squared comparison has
difference $D-p(3-2p)^2=(1-2p)(1-5p+2p^2)>0$, by substitution at
$p=(93/200)^2$ and monotonicity of the last factor.
For $n=2$, $8p/D-pD$ increases up to $p=1/4$ by differentiation,
where it is less than one. For $n\ge3$ use $4p/D\le11/18$
and $4(11/18)^3<1$.

\paragraph{Only $S$ with more than one special edge.}
For each edge let $k\ge1$ count the letters special elsewhere.
The imaginary entries are $t^k<1/2$, the real entries
$2(2t)^k/D^n-t^k$. For $n\ge3$ the latter have absolute value
below $1/2$. Indeed the lower bound is $-t^k$ and for $k=1,2,3$
an upper bound is
$2(93/100)^k/(1+2(23/50)^2)^3-(23/50)^k<1/2$.
For $k\ge4$ use $2(2/3)^4<1/2$. Thus both are strictly diagonally
dominant. For $n=2$ the counts are $1,1,2$. The first two real
entries coincide and have modulus below $2/3$ by the same bound
with denominator exponent two. The third lies in $(0,1)$ since
$D<2$ and $2\mu^2<1$. The preceding determinant test applies.
\newpage
\paragraph{At least one $W_e$.}
Only edge $e$ can survive. Two distinct $W$ types give zero entries.
If a $D_e$ occurs, then $b'=0$ on $e$ and $2|g|\le2\xi<1$.
If $D$ letters occur only on other edges and at least one occurs,
then $g=0$ on $e$ and $|b'|\le t<1$.
With no $D$ letters and only one $W$ type, let $k$ count
the $S$ letters special elsewhere.
The two moduli on $e$ are $t^k$ and $\big|2|g|-t^k\big|$, since the sign
of $g$ is the transpose sign at either end. For $k=0$ exactly one
modulus is one since $0<|g|<1$. For $k\ge1$ use $|g|\le\mu^k$,
$2\mu-t<1$ and $2\mu^2<1$.

\paragraph{Some $D$ and no $W$.}
Two distinct $D$ types leave at most one $b'$ of modulus at most $t$
and no $g$. Otherwise let $e$ be the common special edge of $j$ letters
of type $D$. On it $b'=0$ and $g$ has sign $(-1)^j$.
Elsewhere $g=0$ and the product of the two $b'$ has sign $(-1)^j$.
Thus in either matrix the product of the three entries is nonnegative,
and their moduli are bounded by $2\xi,t,t$. All two-row principal
minors are positive and the determinant exceeds $1-4/9-1/2>0$.

\paragraph{Passing from the Hessian to a local maximum.}
For each edge, either of its two $S$ letters, its $W$ letter or zero
can occur at each position in a null word. Excluding the all-zero
word gives $4^N-1$ such words per edge, each contributing one real
dimension. The kernel therefore has dimension $4+3(4^N-1)$.
Complex vertex scalars with product one supply four dimensions.
On each edge apply $U,\overline U$ at its two ends, with $U$ special
unitary of size $2^N$. These paired actions fix the target and preserve
norms. Their traceless skew-Hermitian generators are independent
of each other and of the scalar directions by partial traces at each
vertex. These symmetries exhaust the kernel.
On a real linear complement the quadratic form is positive definite,
giving a strict local error minimum there. Multiplying the affine
slice through the identity on the left by the symmetry group gives
an invertible derivative in local coordinates. The inverse function
theorem and error invariance give a local minimum in the full space.
The optimal scalar varies continuously near the identity and equals
one there for $Y$. Absorb it into one vertex to obtain the local
score maximum.

\newpage
\subsection{An explicit improvement}
Let $H=196I_4+7(X\otimes I+I\otimes X)-12X\otimes X$,
whose least eigenvalue is 170. Put $V=(H\otimes H\otimes H)T$.
To compare $A(V)$ with $A(T)=8/D$, compute
\[
 P(t)=D\ip M V^2-8\norm V_\F^2.
\]
All data are real. In a real orthonormal eigenbasis of $X$, put
$h(a,b)=196+7(a+b)-12ab$. For $a,b,c\in\{-1,1\}$ write
\begin{align*}
 v&=h(a,b)h(a,c)h(b,c)(1+tabc),\\
 w&=t\,h(a,b)h(-a,c)h(-b,-c).
\end{align*}
Indeed $I,X$ match signs across an edge while $Z$ flips signs
in the standard real Hadamard basis. The matched and flipped
coordinates are disjoint, giving $\ip M V=\sum v$ and
$\norm V_\F^2=\sum(v^2+w^2)$ over the eight choices.
For $u=50t-23$ the coefficients of $50^4P(t)/12544$ in ascending
powers of $u$ are
\[
\begin{gathered}
 22782190357718,\quad 622235336945264,\quad -67168573858848,\\
 -747207044584,\quad 98196098 .
\end{gathered}
\]
On $0\le u\le2$ use $u^2\le2u$ and $u^3\le4u$ to get a lower bound
$22782190357718+484909361049232u>0$.
Thus the improvement holds up to $t=1/2$, although we use local
maximality only on the interval of Theorem~\ref{trap}.
Changing just one copy improves every power by multiplicativity
of the score on tensor products with product targets.
This completes the proof of Theorem~\ref{trap}. \hfill$\square$

\paragraph{Verification.}
The accompanying scripts check the square completion and the small
matrix identities exactly and test the complex endpoint equations
numerically. They also check the one-copy table, sample the Hessian
at one and two copies, and recover the improvement polynomial twice.
Run \texttt{python3 verify.py} in the release archive. In \texttt{checks/},
\texttt{joint.py} computes the table by direct contraction, while
\texttt{interval.py} and \texttt{dual.py} use coordinates and sign sums,
respectively. The proofs do not rely on floating-point tests.
{\small\paragraph{Contributions.}
Zhonghan Wang selected the problem and directed the study of fixed
error and four products. OpenAI Codex developed the derivations,
wrote the code and drafted and revised the paper. Google Gemini
reviewed an anonymous draft.
\href{https://github.com/Wangzhonghan311/matrix-multiplication-overlap/releases/tag/v1.0.0}{Code and checks}
are available under Apache 2.0. The paper is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.\par}

\end{document}